\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.05in,top=0.97in,bottom=0.98in,headsep=0.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,tikz}
\usepackage{epstopdf-base}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},
 pdftitle={Exact three-block bounds for graph tensors with a dominant edge},
 pdfsubject={Exactness and stability of the Ptolemy--Zhou relaxation},
 pdfkeywords={graph tensors, asymptotic rank, maximum cut, Ptolemy inequality}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\PZ}{B_{\mathrm{PZ}}}
\newcommand{\tr}{\mathsf T}
\newcommand{\F}{\mathbb F}
\newcommand{\cat}{\mathrm{CAT}(0)}
\newcommand{\E}{\mathbb E}
\newcommand{\ab}{\mathbf e_{ab}}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{floorleft}{230A}\mapdelimiter{floorright}{230B}
  \mapdelimiter{ceilingleft}{2308}\mapdelimiter{ceilingright}{2309}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[Three-block bounds with a dominant edge]{Exact three-block bounds for graph tensors with a dominant edge}
\author{Josh Winters}
\date{17 December 2026}
\begin{abstract}
Fix a nonnegatively weighted graph and increase the weight of one edge.
We prove that above an explicit threshold the Ptolemy--Zhou relaxation
equals the three-block bound. After removing isolated vertices,
every maximizing pseudometric collapses to a cut or to three points
determined by a family of maximum cuts. Under the stated tensor
inputs this determines the exact asymptotic rank exponent over every
field, even when it exceeds the maximum cut. We also treat a bipartite
set of heavy edges. For perturbations at the reciprocal scale we
interpolate between two optimal cuts to compute the first correction
to the three-block bound and, conditionally, to the tensor exponent.
We prove exact equality with the relaxation in a neighborhood at that scale.
\end{abstract}
\maketitle

\section{One increasing weight}

On a finite vertex set $V$, put weight $q$ on $ab$ and keep all other
weights fixed. An optimal cut eventually separates $a$ and $b$.
If a vertex of positive degree can switch sides at no cost, giving
it a third label yields a strict improvement.

Let $w$ be the nonnegative residual weights, with $w_{ab}=0$, and
write $W=\sum_{i<j}w_{ij}$. The objective is $w+q\ab$, where $\ab$
is the unit weight on $ab$. An \emph{anchored cut} places $a$ on the
left and $b$ on the right. Write $w(X)$ for the residual weight crossing
a cut $X$. Set
\[
 M=\max_{X\ \mathrm{anchored}}w(X),\qquad
 g=\min\{M-w(X):X\ \mathrm{anchored},\ w(X)<M\}.
\]
If all anchored cuts tie, put $g=W$. Assume $W>0$ throughout the
fixed-weight theorem. For $W=0$ the answer is simply $q$.

Following Wang, Cao, Li and Gao \cite[Theorem~34]{Wang}, fix
the sides of all vertices outside $C\subseteq V\setminus\{a,b\}$.
If every assignment on $C$ gives an optimal anchored cut, call
this family an \emph{optimal cube} with free set $C$. This includes
single cuts with $C=\varnothing$. Put
\[
 b_i=\tfrac12\sum_{j\ne i}w_{ij},\qquad
 H_C=\sum_{i\in C}b_i,\qquad H=\max_{\text{optimal cubes}} H_C.
\]
No positive edge joins two free vertices, since the mixed difference
of the cut values in these two bits has magnitude twice their edge
weight. Flipping one bit then shows that each $i\in C$ has weight
$b_i$ to each fixed side. In particular $H\le M$.

For any nonnegative weights $v$ and symmetric table $d$ we write
$v\cdot d=\sum_{i<j}v_{ij}d_{ij}$. A Ptolemy--Zhou table is a
pseudometric on $V$ satisfying
\begin{equation}\label{eq:tests}
 d_{ij}d_{kl}\le d_{ik}d_{jl}+d_{il}d_{jk},\qquad
 2m^\tr d m\le1
\end{equation}
for every quadruple and every probability vector $m$, respectively.
A pseudometric has nonnegative symmetric entries, zero diagonal and
the triangle inequalities. The two-site test gives diameter at most one. Denote by $\PZ(v)$
the maximum of $v\cdot d$ on this compact set and by $L_3(v)$ the
maximum with the extra restriction of at most three distinct points
after identifying pairs at distance zero. Such a table is a
\emph{tripod}, allowing coincidences. Indeed, every three-point
metric has distances given by sums of nonnegative arm lengths.
Ptolemy holds automatically on three points.

\begin{theorem}\label{thm:fixed}
Assume $W>0$ and put $Q=q+M-H$. If $q\ge 2^{28}W^4/g^3$, then
\begin{equation}\label{eq:fixed}
 \PZ(w+q\ab)=L_3(w+q\ab)=q+M+\frac{H^2}{4Q}.
\end{equation}
Discard isolated nonanchors when describing the maximizers.
If $H=0$ they are precisely the unit cut tables of optimal anchored
cuts. If $H>0$ all maximizers are given by this construction, and every
choice attains the bound. Take an optimal cube with $H_C=H$ and collapse each fixed side to
its anchor and $C$ to a single point $v$. With $t_*=H/(2Q)$ set
\[
 d_{ab}=1-t_*^2,\qquad d_{av}=d_{bv}=(1+t_*)/2.
\]
\end{theorem}

\subsection*{Application to graph tensors}
For a field $\F$ and a positive integer $n$, put the tensor
$\sum_{k=1}^{2^{\lfloor n v_{ij}\rfloor}}e_k\otimes e_k$ on
each pair $ij$. Take their tensor product, gathering the factors at
each vertex into one. With $T_\F(v;n)$ the resulting graph tensor,
let $\Gamma_\F(v)$ be the limit of
$n^{-1}\log_2\operatorname{rank}_\F T_\F(v;n)$.
We use the bounds of \cite[Lemma~1 and Proposition~3]{Wang}
\begin{equation}\label{eq:sandwich}
 L_3(v)\le\Gamma_\F(v)\le\PZ(v).
\end{equation}
For the lower bound we assume the exact rectangular matrix
multiplication exponent over every field \cite{Rectangular}
in the tensor rank form of \cite[\S2.2, (2.6)]{Wang}. Grouping
vertices into three blocks gives the aggregate edge weights as
dimension exponents. We check the metric formula \eqref{eq:rect} below.

For the upper bound we assume over every field the representation
$\Gamma_\F(v)=\max_\varphi v\cdot d_\varphi$ with attainment
\cite[Proposition~3]{Wang}. Each normalized spectral point gives
a Ptolemy--Zhou table $d_\varphi$ by \cite[Lemma~5.1]{Zhou}
and \cite{Geometry}. Section~\ref{sec:variation} also uses that each
such table embeds isometrically after identification into a geodesic
$\cat$ space \cite[Theorem~4.3]{Geometry}. All conclusions about
$\Gamma_\F$ are conditional on the indicated inputs. The metric
results for $\PZ$ and $L_3$ are independent of them.

\begin{corollary}\label{cor:fixed}
Under \eqref{eq:sandwich}, formula \eqref{eq:fixed} gives
$\Gamma_\F(w+q\ab)$ over every field.
\end{corollary}

Zhou asks whether $\Gamma_\F=L_3$ holds for all nonnegative
weights \cite[Problem~8.2]{Spectral}. Wang et al.\
\cite[Theorem~34]{Wang} give the eventual formula in
\eqref{eq:fixed} for $L_3$ and show that
$q(\Gamma_\F-q-M)\to H^2/4$. They also prove eventual exact
cut equality precisely when $H=0$. In a related setting Liu
\cite[Theorem~5.1]{Liu} obtains the largest flattening rank of
a fixed tensor in the limit of adjoining a large matrix on two
new factors. Here the issue is the entire error after the leading
correction when $H>0$. We obtain exact equality, including a
description of every optimizer in the metric relaxation.
The threshold is intended as a sufficient bound.

\begin{example}\label{ex:five}
Take five vertices $1,\ldots,5$ forming a unit clique and join
$i$ to both anchors with weight $i$ on each edge. Every anchored
cut earns $15$ from these links and at most $6$ from the clique.
Thus $M=21$, $g=2$, and $W=40$. The clique splits $3$ against $2$
at optimality. Each vertex on the larger side can switch by itself.
No two can switch independently in an optimal cube, and $H=7$
by choosing vertex $5$ as the free site. The exact answer for
large $q$ is $q+21+49/(4(q+14))$.
\end{example}

\subsection*{Evaluating the three-block bound}
For a given partition, sum weights across the three pairs of blocks.
Let the resulting weights be $(A,B_a,B_b)$ on the pairs $ab,av,bv$
of a three-point table, with $a,b,v$ used here as block names.
For positive weights define
\begin{equation}\label{eq:masses}
 (\alpha,\beta,\gamma)=
 \frac{(AB_a,AB_b,B_aB_b)}{A(B_a+B_b)+B_aB_b}.
\end{equation}
If all entries are at most $1/2$, the optimum $L$ for this partition
satisfies
\begin{equation}\label{eq:coeff}
 4L(\alpha\beta,\alpha\gamma,\beta\gamma)=(A,B_a,B_b).
\end{equation}
Indeed the common multiplier defines an upper bound by the mass
test on $m=(\alpha,\beta,\gamma)$. It is attained by taking
$d_{ab}=(1-2\gamma)/(4\alpha\beta)$ and cyclically. These distances
are nonnegative and satisfy the triangle inequalities, since
\[
 4\alpha\beta\gamma(d_{ab}+d_{av}-d_{bv})=(1-2\beta)(1-2\gamma).
\]
They give $dm=\mathbf1/2$. For a zero-sum vector $h$ the tripod
arm formula gives $h^\tr d h=-2\sum_i r_i h_i^2\le0$, where $r_i$
are the three arm lengths. Thus the mass test holds at every
probability vector and is tight at $m$.

To see the usual rectangular formula \cite[(2.6)]{Wang}, relabel
so that $A\ge B_a\ge B_b$. When $A B_a>0$, the largest mass
$\alpha$ reaches $1/2$ at $B_b=A B_a/(A+B_a)$. There the optimizer
is the cut isolating $a$, which still attains $A+B_a$ for any
smaller $B_b$. Monotonicity gives the reverse bound. Hence for
all three weights, including zeros,
\begin{equation}\label{eq:rect}
 L=A+B_a+\frac{\big((A+B_a)B_b-A B_a\big)_+^2}{4A B_a B_b},
\end{equation}
where $x_+=\max(x,0)$ and the fraction is zero when the denominator
vanishes. Maximizing over all partitions recovers $L_3$.

\section{Charging distance excess to a third site}\label{sec:transfer}

Fix an admissible table $d$. Set
\[
 D=d_{ab}=1-t^2,\quad h_i=d_{ai}+d_{bi},\quad e_i=h_i-D,
 \quad x_i=\min(d_{ai},d_{bi}),\quad \delta_i=1+t-h_i.
\]
Here $0\le t\le1$ and $e_i\ge0$ by the triangle inequality.
Write $\mathbf u_i$ for a unit mass at $i$.

\begin{lemma}\label{lem:move}
For every $i$ one has $0\le e_i\le t+t^2$ and
$e_i\le2t\sqrt{x_i}$. For every choice of a third site $v$ and
$0<\ell\le1/(2(1+t))$,
\begin{equation}\label{eq:move}
 e_i\le \big(2t+2(1+t)\ell\big)x_i+
           \frac{t\delta_v}{(1+t)\ell}.
\end{equation}
The same $v$ can be used for every $i$, and may be an anchor.
\end{lemma}

\begin{proof}
Put $\beta=1/(2(1+t))$ and $s=t/(1+t)$. The probability
$m=\beta(\mathbf u_a+\mathbf u_b)+s\mathbf u_v$ gives
\begin{equation}\label{eq:third}
 1-2m^\tr d m=1-4\beta^2D-4\beta s h_v
             =2t\delta_v/(1+t)^2 .
\end{equation}
Thus $\delta_v\ge0$ for $t>0$. When $t=0$ use the right derivative
at $s=0$ with anchor masses $(1-s)/2$, which gives $h_v\le1$.

Suppose $a$ is the nearer anchor to $i$. For any masses $m$
a feasible transfer of size $\ell$ from $a$ to $i$ increases
the quadratic expression by
\begin{equation}\label{eq:variation}
 4\ell\big((dm)_i-(dm)_a\big)-4\ell^2 x_i .
\end{equation}
Starting with mass $1/2$ at each anchor gives
$2\ell e_i-4\ell^2 x_i\le t^2$. For $x_i\ge t^2>0$ take
$\ell=t/(2\sqrt{x_i})$. For $x_i<t^2$ use $e_i\le2x_i$.
This recovers \cite[(7.2)]{Wang}, including $t=0$ by the first bound.

Starting instead at \eqref{eq:third}, the potential difference
in \eqref{eq:variation} is at least $\beta e_i-s x_i$ by the
triangle inequality through $a,i,v$. Comparing the increase
with the deficit in \eqref{eq:third} yields \eqref{eq:move}.
Interchanging $a,b$ gives the other case.
\end{proof}

The square-root estimate is useful when the nearest distance is
small on a fixed scale. For very small $x_i$ the linear dependence
in \eqref{eq:move} will allow the cut loss to pay for all such
terms. Its price is a multiple of the slack $\delta_v$.

\section{Independent cuts and exact equality}\label{sec:cubes}

We prove Theorem~\ref{thm:fixed}. Discard isolated nonanchors.
It suffices to consider a table with
$qD+P\ge q+M$, where $P=w\cdot d$, since an optimal anchored cut
attains $q+M$. The theorem's threshold and $P\le W$ give
$t^2\le W/q$, in particular $t\le1/2$ and $D\ge3/4$.

Use the independent rounding of \cite[proof of Theorem~34]{Wang}.
Put $i$ on the right independently with probability $p_i=d_{ai}/h_i$,
so $p_a=0$, $p_b=1$. Write $z_i=\min(p_i,1-p_i)=x_i/h_i$.
Let $u_{ij}$ be the probability of separation and $\rho$ the
probability that the resulting anchored cut is suboptimal.
Ptolemy gives
\begin{equation}\label{eq:pt}
 d_{ij}\le\frac{d_{ai}d_{bj}+d_{aj}d_{bi}}D
         =\frac{h_i h_j}D u_{ij}.
\end{equation}
Since $D/h_i\ge1-t$, we have
$d_{ij}-D u_{ij}\le(2t-t^2)d_{ij}\le2t$. Consequently
\[
 q+M\le qD+D(M-g\rho)+2Wt,\qquad
 t\le 2W/q,\qquad \rho\le 3Wt/g.
\]
Choose
\begin{equation}\label{eq:constants}
 \tau=2^{-12}g/W,\qquad \lambda=g\tau/(128W).
\end{equation}
The threshold and $g\le W$ give
$\rho\le6W^2/(qg)<\tau^2$, $t\le\lambda$ and $q\ge512W/\lambda$.

\subsection*{Optimal cubes under the rounding law}
Put $F=\{i:z_i\ge\tau\}$ and $J=V\setminus(F\cup\{a,b\})$.
We will first expose the bits in $J$. A positive edge inside $F$
would force at least one suboptimal assignment of its two endpoints
conditional on all other bits, by the mixed difference. Each of
the four assignments has probability at least $\tau^2$. This
contradicts $\rho<\tau^2$, so $F$ is independent.

For any fixed assignment on $J$, cut weight is now affine in the
bits of $F$. Unless every assignment of $F$ is optimal, conditional
failure probability is at least $\tau$. Indeed, if a coefficient is
nonzero, condition on all but its bit. If all coefficients vanish,
failure is certain in the case at issue. Thus with probability
at least $1-\rho/\tau>0$ the bits on $J$ specify an optimal cube
on $F$. In particular $H_F\le H$.

For $i\in J$ let $A_i$ be the event, determined by the bits on
$J\setminus\{i\}$, that both choices at $i$ specify optimal cubes
on $F$. Write $a_i'=\Pr(A_i)$.

\begin{lemma}\label{lem:extend}
We have
\begin{equation}\label{eq:extend}
 (1-a_i')z_i\le\rho/\tau\quad(i\in J),\qquad
 \sum_{i\in J}\deg_w(i)a_i'\le6\sqrt{W/g}\,(H-H_F).
\end{equation}
\end{lemma}

\begin{proof}
On $A_i^c$, sampling $i$ has probability at least $z_i$ of leaving
a cube on $F$ that is not optimal. This proves the first bound.

Fix a realization of all bits on $J$ and set $U=\{i\in J:A_i\}$.
When $U$ is nonempty the current cube is optimal. Every $i\in U$
has zero edge weight to $F$ and zero gain from flipping alone.
Flipping $i,j\in U$ together therefore changes the score by
$+2w_{ij}$ if they are on opposite sides and $-2w_{ij}$ if they
are on the same side. Only the latter case can have $w_{ij}>0$,
and then $2w_{ij}\ge g$.

Thus the positive support induced on $U$ has at most $2W/g$
edges. Every nonempty subgraph of minimum degree $k$ has at least
$k(k+1)/2$ edges. Removing a minimum-degree vertex repeatedly and
coloring in reverse uses at most $1+2\sqrt{W/g}\le3\sqrt{W/g}$
colors. For each color class $A$, all flips in $A$ have additive
gains, also independently of the bits in $F$. Thus $F\cup A$
is free, and $\sum_{i\in A}\deg_w(i)\le2(H-H_F)$. Sum over the
colors and average over $J$.
\end{proof}

\subsection*{The objective estimate}
Expanding \eqref{eq:pt} with $h_i=D+e_i$ gives
\begin{equation}\label{eq:charge}
 P\le DM-Dg\rho+\sum_{v\in F}b_v e_v+
       2Wt\rho/\tau+2\sum_{i\in J}\deg_w(i)e_i .
\end{equation}
To see this, the leading term is $D$ times the expected cut value.
Every nonzero product $w_{ij}e_i e_j/D$ has an endpoint in $J$.
Charge the product to one such endpoint, using $1+e_j/D\le2$
when charging $i$. For $v\in F$ the conditional expected crossing
weight incident to $v$ equals $b_v$ whenever the bits on $J$
give an optimal cube. Otherwise it is at most $2b_v$. The extra
contribution is at most $H_F(t+t^2)\rho/\tau\le2Wt\rho/\tau$.

Choose $v$ minimizing $\delta_v$ on $F$, or take $v=a$ if
$F=\varnothing$. Put $\delta=\delta_v$. On each term of the last
sum in \eqref{eq:charge} use the two bounds of Lemma~\ref{lem:move}
with respective weights $a_i'$ and $1-a_i'$. For the second use
$\ell=\lambda$. As $x_i\le(1+t)z_i$ and $z_i<\tau$ on $J$, this gives
\[
 e_i\le a_i'\,2t\sqrt{3\tau/2}+
 (1-a_i')\big((4t+6\lambda)z_i+t\delta/\lambda\big).
\]
By \eqref{eq:extend} and $\sum_i\deg_w(i)=2W$ we obtain
\begin{align*}
 2\sum_{i\in J}\deg_w(i)e_i
 &\le 24\sqrt{3\tau W/(2g)}\,(H-H_F)t\\
 &\quad +4W(4t+6\lambda)\rho/\tau+4Wt\delta/\lambda .
\end{align*}
The square-root coefficient is less than $1/2$. The positive
coefficients of $\rho$ here and in \eqref{eq:charge} sum to at
most $42W\lambda/\tau=42g/128$, whereas $Dg\ge3g/4$.
Using $e_j\le t+t^2-\delta$ on $F$ yields
\begin{align}
 qD+P-(q+M)
 &\le -Qt^2+Ht-\tfrac14g\rho \notag\\
 &\quad -\tfrac12(H-H_F)(t+t^2)-H_F\delta+4Wt\delta/\lambda .
 \label{eq:close}
\end{align}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:fixed}]
Since $0\le\delta\le t+t^2$, the last term is at most
$6Wt^2/\lambda$. As $Q\ge q\ge512W/\lambda$, nonnegativity
of the left side forces $t\le2H/q$, including $t=0$ if $H=0$.
Consequently $4Wt/\lambda\le H/4$. The two subtracted terms on
the second line of \eqref{eq:close} together subtract at least
$H\delta/2$. Completing the square now gives
\[
 qD+P-(q+M)\le -Qt^2+Ht-\tfrac14(g\rho+H\delta)
             \le H^2/(4Q).
\]

For attainment when $H>0$, take the specified tripod. Its triangle
inequalities hold since $0<t_*<1/2$. For a given mass $s$ at the
third point its quadratic expression is largest with equal anchor
masses, when it equals
\[
 (1-t_*^2)(1-s)^2+2(1+t_*)s(1-s)
 =1-\big((1+t_*)s-t_*\big)^2 .
\]
The three weights are $(Q,H,H)$, so its score is
$Q(1-t_*^2)+H(1+t_*)=q+M+H^2/(4Q)$.

Conversely, equality for $H>0$ requires $t=t_*$, $\rho=\delta=0$,
and then $H_F=H$ by \eqref{eq:close}. By \eqref{eq:extend} every
$i\in J$ has $z_i=0$ since its degree is positive. Thus all those
sites coincide with their assigned anchors. Equality in
\eqref{eq:charge} and the estimate on $F$ requires
$h_v=1+t$ for every $v\in F$. The distribution in \eqref{eq:third}
then attains equality. Vary the two anchor masses oppositely there.
The vanishing derivative gives $d_{av}=d_{bv}$. Moreover, splitting
the third mass $s$ equally between any two such sites $v,v'$ adds
$s^2d_{vv'}$ to the quadratic expression. It follows that they all
coincide, as claimed.

When $H=0$, an optimal anchored cut attains equality. In any
maximizer $t=\rho=0$. A nondeterministic nonanchor would give a
free singleton by fixing the other bits at an assignment of
positive probability. This contradicts positive degree and $H=0$.
\end{proof}

\subsection*{Several heavy edges}
The transfer in \cite[Corollary~35]{Wang} gives an exact version
for bipartite support.

\begin{corollary}\label{cor:bip}
Let $E_0$ be a nonempty bipartite edge set and $w$ arbitrary fixed
nonnegative weights of total $W$. Add weights $q_e\ge c$ on
$E_0$, with $c>W$ fixed. Write $R=\sum_{e\in E_0}q_e$.
Compute $M,H$ from $w$ using only cuts that cross all of $E_0$,
with all assignments in a free cube required to do so. Then for
all sufficiently large $R$, uniformly in the allocation,
\[
 \PZ\Big(w+\sum_{ij\in E_0}q_{ij}\mathbf e_{ij}\Big)
 =L_3\Big(w+\sum_{ij\in E_0}q_{ij}\mathbf e_{ij}\Big)
 =R+M+\frac{H^2}{4(R+M-H)} .
\]
The same formula holds for $\Gamma_\F$ under \eqref{eq:sandwich}.
\end{corollary}

\begin{proof}
In any candidate table retain $c$ on each heavy edge and transfer
the remaining added weight to a longest heavy edge $e$. This can
only increase the score. Writing $m=|E_0|$, the resulting dominant
weight is $q'=R-mc+c+w_e$. An optimal cut anchored at $e$
must cross all heavy edges, since a common bipartition exists and
losing $c$ costs more than $W$. No endpoint of a heavy edge can be
free. Thus $M'=M+(m-1)c-w_e$, $H'=H$ and $q'+M'=R+M$.
Apply Theorem~\ref{thm:fixed} with the largest threshold over the
finitely many choices of $e$, using the trivial formula if the
new residual vanishes. The attaining tripod or cut has the same
distance on every heavy edge, so its score is unchanged by transfer.
\end{proof}

\section{The first variation for moving weights}\label{sec:variation}

We now allow a signed perturbation $u$ such that
\[
 v(q)=w+q\ab+u/q
\]
is nonnegative for large $q$. Equivalently, $u$ is feasible if
$u_{ij}\ge0$ whenever $ij\ne ab$ and $w_{ij}=0$. We retain isolated
vertices of $w$ and allow $W=0$. For each optimal cube write $X_0$
and $X_1$ for the cuts putting the free set entirely on the left
and entirely on the right, respectively. Both are identified with
their separation tables when evaluating $u$.

\begin{theorem}\label{thm:first}
Define
\begin{equation}\label{eq:interpolate}
 \Phi_w(u)=
 \max_{\substack{\text{optimal cubes}\\0\le z\le1}}
 \left((1-z)u(X_0)+zu(X_1)+H_C^2 z(1-z)\right).
\end{equation}
Then
\[
 L_3(v(q))=q+M+q^{-1}\Phi_w(u)+o(q^{-1}).
\]
Under the spectral and geometric inputs in Section~1 the same
expansion holds for $\Gamma_\F(v(q))$. The errors are uniform
over fields and bounded sets of feasible $u$.
\end{theorem}

The expansion is not asserted for $\PZ$, since the proof uses
geodesic comparison. For each cube the objective is quadratic. For example,
on a triangle with fixed weights $h>0$ from the two anchors to
the third site, change the first of these weights to $h+s/q$.
The correction is $\max_{0\le z\le1}(sz+h^2z(1-z))$.
The maximizer is interior precisely when $|s|<h^2$.

\begin{proof}
For the lower bound take a cube and write $B=H_C$. The endpoints
of the interpolation are cuts. For $0<z<1$ put
$t=B\sqrt{z(1-z)}/q$ and take distances from the free point $v$
and between the anchors given by
\[
 D=1-t^2,\qquad d_{av}=z,\qquad
 d_{bv}=\big(\sqrt{(1-z)D}+t\sqrt z\big)^2 .
\]
These are squared chord lengths divided by four for three unit
vectors in the plane. From the vector at $a$, use angles
$2\arccos t$ and $2\arcsin\sqrt z$ in opposite directions.
The quadratic expression for masses summing to one equals one
minus the squared norm of their barycenter. Also
$d_{av}+d_{bv}-D=2t\sqrt{Dz(1-z)}+2zt^2\ge0$ and the other two
triangle inequalities are strict for large $q$ by their limits.
Thus this is a feasible tripod. The base score is
\[
 (q+M-B)D+B(d_{av}+d_{bv})
 = q+M+B^2z(1-z)/q+O(q^{-2}).
\]
The limiting table is $(1-z)X_0+zX_1$, giving the lower bound
in \eqref{eq:interpolate}. A cube with $C=\varnothing$ uses
its single cut.

For the upper bound consider maximizing tables for either objective.
A tripod can be embedded in a metric tree, so in either case the
tables embed in $\cat$ spaces. Pass to a subsequence on which the
probabilities $p_i$ from Section~\ref{sec:cubes} converge, writing
$y_i$ for the limits. Indeed, comparison with an optimal anchored
cut first gives $qt^2\le W+O(q^{-1})$, so $D>0$ eventually.
The bound following \eqref{eq:pt} gives
\[
 qt^2\le 2Wt+O(q^{-1}),\qquad t=O(q^{-1}).
\]
It also gives $\E w(X)\to M$ for the independent random cut $X$
by keeping its expected weight in place of the upper bound $M$.
Hence the limiting independent cut is optimal almost surely.
The indices $C=\{i:0<y_i<1\}$ are free with all other sides
fixed by $y$.

We need the limiting distances even on pairs where $w_{ij}=0$.
Since $h_i\to1$, the distances to $a,b$ tend to $y_i,1-y_i$.
By squared distance comparison the distance squared to the point
at fraction $y_i$ along the anchor segment is at most
\[
 (1-y_i)d_{ai}^2+y_i d_{bi}^2-y_i(1-y_i)D^2\longrightarrow0 .
\]
Thus $d_{ij}\to |y_i-y_j|$. This is the only use of $\cat$
comparison in the proof.

For $i\notin C$, Lemma~\ref{lem:move} gives
$e_i\le2t\sqrt{x_i}=o(q^{-1})$. For $i\in C$, the expected
incident crossing weight tends to $b_i$. Expanding \eqref{eq:pt}
as in \eqref{eq:charge} therefore gives
\begin{equation}\label{eq:slice}
 w\cdot d\le DM+\sum_{i\in C}b_i e_i+o(q^{-1}).
\end{equation}
We now use all free sites in a single mass test. Give $i\in C$
mass $s_i=b_i/(2q)$, put $S=\sum_{i\in C}s_i$, and give
the anchors masses $(1-S\pm r)/2$, with the plus sign at $a$ and
\[
 r=D^{-1}\sum_{i\in C}s_i(d_{ai}-d_{bi}).
\]
These masses are feasible for large $q$. Substitution in
\eqref{eq:tests} gives
\[
 D(1-S^2+r^2)+2(1-S)\sum_{i\in C}s_i e_i+
             2\sum_{i,j\in C}s_i s_j d_{ij}\le1 .
\]
Write $B=H_C$ and $\mu=\sum_{i\in C}b_i y_i$. Since
$qS=B/2$ and $qr\to\mu-B/2$, multiplying by $q^2$ bounds the
combination $q^2(D-1)+q\sum b_i e_i$ from above. Together with
\eqref{eq:slice} this gives
\begin{align}
 \limsup q\big(v(q)\cdot d-q-M\big)
 &\le \sum_{i<j}u_{ij}|y_i-y_j|+B\mu-\mu^2
   -\tfrac12\sum_{i,j\in C}b_i b_j|y_i-y_j| . \label{eq:affine}
\end{align}
Here and below the limit is along the chosen subsequence.

Fix the order of the $y_i$ on $C$ and fix $\mu$. The right side
of \eqref{eq:affine} is affine on this slice of the ordered simplex.
The simplex vertices are the zero-one vectors with a single
threshold in this order. In barycentric coordinates the only
equalities are normalization and the mean $\mu$. An optimal
extreme point thus uses at most two vertices, since three positive
coordinates would admit a two-sided perturbation. These two
threshold cuts are nested. The labels on which they differ form
a free subcube and have a common coordinate $z$.
The last three terms in \eqref{eq:affine} equal
\[
 \sum_{i,j\in C}b_i b_j\big(\min(y_i,y_j)-y_i y_j\big).
\]
Only pairs in that subcube contribute, giving its squared free
weight times $z(1-z)$. The first term is exactly the linear
interpolation of $u$ between its two endpoint cuts. This proves
the upper bound, with a single threshold giving the cut case.

The argument allows the field to vary. For bounded varying
perturbations take a convergent subsequence $u_q\to u$. The
limit is feasible eventually since it is nonnegative wherever
both $w$ and $\ab$ vanish. Replacing $u_q$ by $u$ changes each
scaled score and $\Phi_w$ by at most $\|u_q-u\|_1$. This proves
the stated uniformity.
\end{proof}

\begin{example}[A change of the free vertex]\label{ex:transition}
In Example~\ref{ex:five}, change only the weight on $a5$ from
$5$ to $5+s/q$. If vertex $5$ is free, the coefficient of $1/q$
in Theorem~\ref{thm:first} is optimized by maximizing
$sz+49z(1-z)$ over $0\le z\le1$. Subtracting the better of the
two cut corrections, $\max(0,s)$, leaves $(49-|s|)_+^2/196$.

If $5$ is fixed, at most one other vertex is free and its half-degree
is at most $6$. We can take $4$ free while fixing $5$ on either
side by splitting the clique vertices other than $4$ two against
two. Hence the best excess in this case is $6^2/4=9$. Overall,
\[
 \Phi_w(s\mathbf e_{a5})-\max(0,s)
   =\max\{9,(49-|s|)_+^2/196\}.
\]
As Figure~\ref{fig:transition} shows, the optimal free vertex changes at $|s|=7$
in the limiting problem,
well before the maximizer for vertex $5$ alone reaches an endpoint.
\end{example}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=0.54cm,y=0.53cm,font=\small]
  \draw[->] (0,6.5) -- (16,6.5) node[right] {$|s|$};
  \draw[->] (0,6.5) -- (0,13.4);
  \draw[thin,black!45,densely dotted] (7,6.5) -- (7,9);
  \foreach \x in {0,7,14}
    \draw (\x,6.5) -- ++(0,-.12) node[below] {$\x$};
  \draw (0,12.25) -- ++(-.12,0) node[left] {$49/4$};
  \draw (0,9) -- ++(-.12,0) node[left] {$9$};
  \draw[black!55,dashed] (0,9) -- (7,9);
  \draw[black!55,dashed,domain=7:13,samples=30] plot (\x,{(49-\x)^2/196});
  \draw[teal!85!black,very thick,domain=0:7,samples=30] plot (\x,{(49-\x)^2/196});
  \draw[teal!85!black,very thick] (7,9) -- (15,9);
  \fill (7,9) circle (1.7pt);
  \node[anchor=west] at (3,11.75) {vertex $5$ free};
  \node[above] at (11,9.1) {vertex $4$ free};
\end{tikzpicture}
\caption{Excess over the best cut at order $1/q$ in
Example~\ref{ex:transition}. The dashed pieces show the lower of the
two candidate values. The vertical axis starts above zero.}
\label{fig:transition}
\end{figure}

\section{An exact neighborhood at the reciprocal scale}

The preceding expansion allows ties between distinct optimal cubes.
When the perturbation is small, the loss from using a cube of lower
free weight rules it out. We show that even the possible splitting
of a free site into several nearby points can then be excluded.

\begin{theorem}\label{thm:neighborhood}
Suppose $H>0$ and every nonanchor has positive residual degree.
There exist $c>0$ and $q_0$, depending only on $w$ and the chosen
anchors, such that for $q\ge q_0$, $\|u\|_1\le c$ and $v(q)\ge0$,
\[
 \PZ(v(q))=L_3(v(q)).
\]
Every maximizing table has at most three sites after identification.
Under \eqref{eq:sandwich} the same value gives $\Gamma_\F(v(q))$
over every field.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:neighborhood}]
Choose $c>0$ so small that
\begin{equation}\label{eq:choices}
 8c<H^2-H_C^2\quad(H_C<H),\qquad
 5c<b_i b_j\quad(i\ne j\text{ nonanchors}),\qquad 2c<H^2.
\end{equation}
In the first inequality use all optimal cubes with the indicated
property. Only finitely many inequalities occur. Suppose a sequence
$q\to\infty$ with $\|u\|_1\le c$ has maximizing Ptolemy--Zhou
tables $d$ with more than three distinct sites. This also covers
any strict gap. The initial estimates in Section~\ref{sec:variation}
give $t=O(q^{-1})$ and a limiting optimal cube with free set $C$.
They require only \eqref{eq:tests}. The estimate \eqref{eq:slice}
also holds without geodesic comparison, since its proof uses only
the limiting cut probabilities. With $e_i\le t+t^2$ it gives
\[
 \limsup q(v(q)\cdot d-q-M)\le H_C^2/4+c
\]
by maximizing $-(q+M-H_C)t^2+H_Ct$. The unperturbed tripod in
Theorem~\ref{thm:fixed} gives a lower limit at least $H^2/4-c$.
Thus $H_C=H$ by \eqref{eq:choices}.

\subsection*{The fixed sides}
Write $J=V\setminus(C\cup\{a,b\})$ and $Z=\sum_{i\in J}z_i$.
Let $d'$ result from sending each $i\in J$ to its limiting anchor,
leaving $C$ in place. This pullback is feasible. For large $q$
these are the nearer anchors.
We claim that along this subsequence there are $k,K>0$ with
\begin{equation}\label{eq:pin}
 v(q)\cdot(d-d')\le-k Z+K\sum_{i\in J}e_i .
\end{equation}
For each $i\in J$, some assignment of $C$ must be suboptimal
when only $i$ changes sides in $J$. Otherwise $C\cup\{i\}$ is
free, contradicting $H_C=H$ and $b_i>0$. The probability of this
assignment of $C$ has positive limit, and the probability that all
other vertices of $J$ take their limiting sides tends to one.
The events for distinct $i$ are disjoint. Hence $M-\E w(X)$
is at least a positive multiple of $Z$. For $J=\varnothing$
the claim is immediate.

On every positive base edge \eqref{eq:pt} is exact for $d'$,
since $C$ is independent and at least one endpoint is an anchor
after the identification. Subtract that equality from the upper
bound for $d$, expanding $h_i=D+e_i$. The leading difference
is $D(\E w(X)-M)$. Terms involving an excess in $J$ cost
$O(\sum_{i\in J}e_i)$. A free excess multiplies a change of
crossing probability at most $Z$ by coupling the two cuts with
common bits on $C$. Such terms cost $O(tZ)$. The change to the
perturbation score costs $O(cZ/q)$ since site $i$ moves through
distance $x_i\le(1+t)z_i$. Absorbing the two vanishing coefficients
of $Z$ proves \eqref{eq:pin}.

\subsection*{The free set}
Compute the actual interblock weights $(A,B_a,B_b)$ under $v(q)$
for the two fixed sides and $C$. Here $A=q+O(1)$ and
$B_a,B_b=H+O(c/q)$. We have $A|B_a-B_b|<B_aB_b$ eventually
by \eqref{eq:choices}, and $B_aB_b<A(B_a+B_b)$.
Thus the masses \eqref{eq:masses} are below $1/2$. The corresponding
value $L$ for this partition satisfies \eqref{eq:coeff}, and
\[
 L/q\to1,\qquad q\gamma\to H/2,\qquad
 \alpha,\beta\to1/2,\qquad |\alpha-\beta|=O(q^{-1}).
\]

Split mass $\gamma$ over $C$ in proportions $r_i=b_i/H$, keeping
$\alpha,\beta$ on the anchors. Denote the resulting law by $m$ and
put $\Delta=1-2m^\tr d m\ge0$. Then
\begin{equation}\label{eq:split}
 v(q)\cdot d'\le L(1-\Delta)
   -4L\gamma^2\sum_{\substack{i<j\\i,j\in C}}r_i r_jd_{ij}
   +\frac{5c}{q}\operatorname{diam}_d C .
\end{equation}
Indeed, \eqref{eq:coeff} distributes weight $B_a r_i$ from the
first side to $i$. The actual vector of these weights differs by
a zero-sum vector of norm at most $2c/q$ in $\ell_1$, because
before perturbation the weights were exactly $b_i$. Distances
from the anchor vary by at most the diameter of $C$. The other
side has the same estimate and the total internal weight is at
most $c/q$. The subtracted term removes the internal pairs in
the mass test. Since $4qL\gamma^2 r_i r_j\to b_i b_j$, the last
two terms together are nonpositive and strictly negative whenever
the diameter is positive, by considering a pair realizing it.

Finally move mass $\ell$ from the nearer anchor of $i\in J$ to $i$.
For donor $a$, the potential difference in \eqref{eq:variation}
is at least $\beta e_i-(|\alpha-\beta|+\gamma)x_i$. For donor $b$
interchange the anchors. Since both masses exceed $1/3$ eventually,
for each fixed $0<\ell<1/3$ we obtain
\[
 e_i\le\frac{3\Delta}{4\ell}
       +3\big(\ell+|\alpha-\beta|+\gamma\big)x_i .
\]
Choose $\ell$ small enough that $3K\ell<k/4$, then take $q$ large.
Using $\sum_{i\in J}x_i\le(1+t)Z$, \eqref{eq:pin} is bounded above by
$-kZ/2+3K|J|\Delta/(4\ell)$. The second term is at most
$L\Delta/2$ eventually. Combining with \eqref{eq:split} bounds
$v(q)\cdot d$ by $L$, with equality requiring $Z=0$ and zero
diameter on $C$. As $L$ is attainable, this contradicts the choice
of the sequence.
\end{proof}

\section*{Research process}
AI agents developed and reviewed the arguments, searched the literature,
ran finite checks and drafted the manuscript. The proofs here are
analytic. A separate Lean development checks the two-bit flip identity,
the mass transfer inequality under its distance hypotheses and the
scalar estimate closing the fixed-weight proof. It does not formalize
the full graph or tensor results. No independent human review is claimed.

\end{document}